\documentclass[11pt,a4paper]{article}
\usepackage[width=161mm,height=240mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,booktabs}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\title{Positive signal senders for triangles\\in graphs without four-cliques}
\author{Zhonghan Wang}
\date{12 December 2026}

\begin{document}
\maketitle

\begin{abstract}
A positive signal sender for triangles is a graph in which one can
colour the edges red and blue without creating a monochromatic triangle,
but two specified edges always receive the same colour. We prove that
in every \(K_4\)-free graph of order at most 18, any two distinct edges
can be given different colours while avoiding monochromatic triangles.
Thus a \(K_4\)-free positive signal sender has at least 19 vertices,
even for adjacent edges. A certificate of colourings on nine vertices
reduces the proof to seven exceptional graphs.
\end{abstract}

\section{Introduction}

All graphs are finite and simple. Call a red--blue colouring of the edges
\emph{valid} if no triangle is monochromatic. Two distinct edges, called
\emph{terminals}, are \emph{separated} if they receive different colours.
A \emph{positive signal sender} for two colours and triangles has a valid
colouring and admits none separating its terminals. Signal senders go
back to Burr, Erd\H{o}s and Lov\'asz~\cite{BEL}. We use the convention of
Liebenau~\cite[Definition 5.2.4]{Liebenau}, which allows adjacent terminals.

\begin{theorem}\label{thm}
Let \(G\) be a \(K_4\)-free graph on at most \(18\) vertices. For any two
distinct edges of \(G\) there is a valid colouring separating them.
\end{theorem}

In particular, a \(K_4\)-free positive signal sender has order at least
\(19\). The theorem prescribes the two colours in either order, by
interchanging red and blue. Existence of a valid colouring alone follows
in this range from the bound \(F_e(3,3;4)\ge 21\) of Bikov and
Nenov~\cite{BN}. Here \(F_e(3,3;4)\) is the least order of a \(K_4\)-free
graph with no valid colouring. We do not use that bound. We discuss an
application to a particular construction of such graphs in
Section~\ref{gluing}.

The main step is to colour the graph outside a closed neighbourhood in
a way that extends over \emph{every} compatible set of edges between the
two parts. A choice of one endpoint of each red edge controls the
extension. This allows us to compare colours without enumerating the
original graphs of order \(18\).

\section{The choice of a centre}

Suppose the theorem fails and choose a counterexample \(G\) of minimum
order with its two terminals. Let \(T\) be their set of endpoints. Call
vertices outside \(T\) \emph{internal}. For an internal vertex \(v\), write
\[
 H=G[N(v)], \qquad O=G[V(G)\setminus (N(v)\cup\{v\})].
\]
We call \(H\) the link and \(O\) the outer graph of \(v\). We also use
\(H\) and \(O\) for their vertex sets. The link is triangle-free since
\(G\) is \(K_4\)-free.

\begin{lemma}\label{degree}
Every cut of \(H\) leaves at least two edges uncut. In particular,
\(d(v)\ge 8\). If \(d(v)=8\), then \(H\) contains no \(K_{3,3}\).
\end{lemma}

\begin{proof}
By minimality, \(G-v\) has a valid separating colouring. Colour the
edges from \(v\) to one side of a cut red and those to the other side
blue. A monochromatic triangle through \(v\) would use an uncut edge.
If there is just one such edge, choose the orientation of the cut so
that its two spokes have the opposite colour. This proves the first
assertion.

To see the degree bound, let \(L\) be triangle-free of order at most
seven. If \(\Delta(L)\le 2\), its paths and cycles include at most one
odd cycle, so a cut misses at most one edge. Otherwise choose a vertex
\(u\) of maximum degree. Put the independent set \(N_L(u)\) on one side
and the remaining vertices on the other. Only the at most three
non-neighbours of \(u\) distinct from \(u\) can contribute uncut edges.
If they contribute two or more, they induce a path of length two and
\(d_L(u)=3\). Moving the middle vertex to the first side leaves at most
one uncut edge, since its degree is at most three.

Finally, in an eight-vertex triangle-free graph containing \(K_{3,3}\),
each of the two extra vertices has neighbours in at most one of its
parts. Extend the bipartition to cut all edges except possibly the edge
between these two vertices.
\end{proof}

We shall use the following set \(W\) of internal vertices as centres.
\begin{itemize}
\item For disjoint terminals, \(W\) consists of internal vertices missing at least
one vertex of \(T\).
\item For adjacent terminals \(ab,ac\), \(W\) consists of internal vertices missing
at least one of \(b,c\).
\end{itemize}
Here a vertex misses another if they are nonadjacent. For every \(v\in W\)
we have \(|O|\le 18-1-8=9\). At most one terminal lies in \(H\), and
if both terminals join \(H\) to \(O\) they have different endpoints
in \(O\). Indeed, a shared outer endpoint would have to be \(a\), with
both \(b,c\) in \(H\). These are the only two restrictions we impose on
terminal positions. In particular, an outer edge may meet another outer edge or a cross edge.

\section{Extending an outer colouring}

A \emph{scheme} on \(O\) consists of a valid colouring of \(O\) and a
choice of one endpoint, called its \emph{pivot}, for each red edge.
We impose two conditions.
\begin{enumerate}
\item No vertex is a pivot twice.
\item If \(xz\) is blue and \(x,z\) are pivots of \(xy,zw\), respectively,
then \(O[\{x,y,z,w\}]\) contains a triangle. We allow \(y=w\).
\end{enumerate}

\begin{lemma}\label{lift}
Every scheme extends to a valid colouring of \(G\). Colour \(H\) blue
and all edges at \(v\) red. Colour a cross edge \(hx\), with \(h\in H\)
and \(x\in O\), blue precisely when \(x\) is the pivot of a red edge
\(xy\) and \(h\) is adjacent to \(y\).
\end{lemma}

\begin{proof}
Triangles through \(v\) have a blue base and two red spokes. A triangle
on a red outer edge and a vertex of \(H\) has a blue cross edge at the
pivot. For a blue outer edge \(xz\), two blue cross edges from \(h\)
would put all of \(x,y,z,w\) in \(N(h)\) in condition 2, giving a
\(K_4\). Finally, if a blue edge of \(H\) has both ends joined in blue
to \(x\), both ends see the other endpoint of the unique red edge
assigned to \(x\). The four vertices form a \(K_4\).
\end{proof}

For any vertex \(u\) put \(N_O(u)=N(u)\cap O\). The \emph{type} of a
cross edge \(hx\) is
\[
 (x,S), \qquad S=N_O(h)\cap N_O(x).
\]
The set \(S\) is independent, since an edge inside \(S\) completes a
\(K_4\) with \(hx\). By Lemma~\ref{lift} the type is
blue precisely when the red edge assigned to \(x\) goes to \(S\).

There is one useful freedom. If \(S=\emptyset\) and a scheme leaves
\(x\) unused as a pivot, all cross edges at \(x\) are red. We can turn
\(hx\) blue alone. There is no triangle on \(hx\) with a second outer
vertex, and a triangle on \(hx\) with a second link vertex retains a
red cross edge. Use the original colouring if it separates the terminals,
and otherwise make this change. Thus we may omit this type from all
comparisons as soon as one such scheme is available.

\section{The finite calculation}\label{finite}

For a nonempty list of schemes form a column of colours across the list
for each of the following objects.
\begin{itemize}
\item One symbol for an edge of \(H\), always blue.
\item Each edge of \(O\), with its colour in the scheme.
\item Each type \((x,S)\) with \(S\subseteq N_O(x)\) independent, subject
to the omission just proved.
\end{itemize}
Compare the columns of every pair of distinct objects, except two
cross types with the same outer endpoint. A \emph{collision}
is a compared pair with identical colour columns. A difference in any
row gives a separating colouring by Lemma~\ref{lift}. Some pairs might
never occur together in a host graph, which only adds comparisons.

\begin{lemma}[Certificate]\label{cert}
For every \(K_4\)-free graph \(O\) of order nine other than \(K_{3,3,3}\),
there is a nonempty list of schemes with the following properties.
\begin{enumerate}
\item If there is a collision, \(O\) has no isolated vertex and the
collision is between two cross types \((x,A),(y,B)\) with \(x\ne y\).
\item If \(A\subseteq\{y\}\) and \(B\subseteq\{x\}\) in a collision,
then \(A=B=\emptyset\).
\item Suppose a collision has \(A=B=C\ne\emptyset\). Give each vertex of
\(D=O\setminus(\{x,y\}\cup C)\) the two bits recording adjacency to
\(x,y\), in that order. The vertices with bits \(00\) form a clique.
There is an independent triple in \(D\) with the same bits on all three
vertices, one of which misses a vertex of \(C\).
\end{enumerate}
\end{lemma}

\begin{proof}[Verification]
The file \texttt{evidence/schemes9.txt.gz} has one record per graph. Each
uncompressed line gives nine decimal adjacency masks on \(0,\ldots,8\)
(bit \(j\) denotes vertex \(j\)), a count \(q\) and \(q\) words of nine
digits. Digit \(0\) at position \(i\), counted from zero, leaves \(i\)
unused. Digit \(j+1\) makes \(i\) the pivot of \(ij\). These assignments
specify all the red edges.

\emph{Coverage.}
The verifier checks symmetry, absence of loops and triangle-freeness
of each neighbourhood. For each vertex it sorts the degrees of its
neighbours into a multiset, encoded by multiplicities in base \(16\).
It orders vertices by these codes, tries every ordering within ties
and takes the least lower triangular adjacency word. These codes are
isomorphism invariants. Equal words identify isomorphic graphs, and
every isomorphism preserves the allowed orderings. The number of
orderings attaining the minimum is therefore \(|\operatorname{Aut}(O)|\),
since any one such ordering is taken to every other by a unique
automorphism. Repeated minima from different records are rejected.

Obtain lists \(\mathcal L_n\) for \(0\le n\le 9\) by deleting \(9-n\)
isolates from each record having enough of them. Each record contributes
once to each eligible list. Padding back proves distinctness. For a graph
\(J\) of order \(n\), put
\[
 w(J)=\frac{n!}{|\operatorname{Aut}(J)|},\qquad
 b(J)=\#\{U\subseteq V(J): J[U]\text{ is triangle-free}\}.
\]
The verifier tests all subsets, including the empty set. Deleting \(r\)
of \(t\) isolates multiplies the automorphism count by \((t-r)!/t!\)
and divides \(b\) by \(2^r\). Starting with the empty graph, the verifier
checks for \(1\le n\le 9\) that
\[
 \sum_{J\in\mathcal L_n}w(J)
   =\sum_{I\in\mathcal L_{n-1}} w(I)b(I).
\]
If the preceding list is complete, the right side counts all labelled
\(K_4\)-free graphs on \(\{1,\ldots,n\}\) exactly once. The neighbours of
vertex \(n\) must induce a triangle-free graph, and every such choice
works. The left side counts disjoint orbits of valid graphs, so equality
proves completeness by induction. The last two lists have \(6\,431\)
and \(103\,164\) classes, accounting for \(147\,141\,138\) and
\(26\,444\,063\,268\) labelled graphs, respectively.

\emph{Schemes and comparisons.}
The only record with \(q=0\) has all degrees six and equal open
neighbourhoods for nonadjacent vertices. This partitions the vertices
into three independent triples with all edges between them. For each
of the \(3\,229\,561\) words in the other records the verifier checks
that every assignment is an edge, no edge is assigned twice, both
colour classes are triangle-free, and condition 2 holds for every blue
edge joining pivots. Condition 1 is built into the word.

There are at most 51 words per graph. Each colour column fits in a
64-bit integer, with one bit per word and \(1\) for blue.
For an outer edge \(xy\) the bit is \(1\) if neither endpoint claims
\(xy\). For \((x,S)\) the bit is \(1\) if the digit at \(x\) names a
vertex of \(S\). The verifier enumerates every independent subset of
each neighbourhood and examines all pairs in each block of equal
columns, with the sole pair exclusion above. It checks assertions 1
and 2 directly. For assertion 3 it tests all pairs in the \(00\) class
and searches all three-element subsets of each bit class for the
specified triple.

For example, in record \(2\,136\) the outer edge \(\{2,4\}\) meets a
cross edge of type \((2,\{6,7,8\})\). In the word \texttt{467635000},
vertex \(4\) claims \(\{2,4\}\), making it red, while vertex \(2\)
claims \(\{2,6\}\), making the cross edge blue. Without this word the
two columns agree on all other \(37\) rows.

\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Record number & Collisions & With \(A=B\ne\emptyset\)\\
\midrule
\(2\,077\)   & 3 & 0\\
\(10\,548\)  & 1 & 0\\
\(30\,148\)  & 33 & 6\\
\(37\,717\)  & 1 & 0\\
\(37\,730\)  & 1 & 1\\
\(37\,736\)  & 1 & 1\\
\midrule
Total & 40 & 8\\
\bottomrule
\end{tabular}
\end{center}

The table lists every record with collisions, numbering lines from
one. Record \(10\,540\) is \(K_{3,3,3}\). The other \(103\,157\)
records separate every required pair. The calculation uses only the
supplied words and does not require the search for schemes to be
exhaustive. To reproduce it, run \texttt{./verify\_schemes.sh} to compile
and execute \texttt{src/check\_senders.cpp}.
\end{proof}

If \(|O|<9\), add isolates to reach order nine. The new graph has a
scheme list without collisions. Restriction preserves all scheme
conditions, cross types and colours on the original vertices. Thus
every centre in \(W\) has \(|O|=9\) in our counterexample, forcing
\(|V(G)|=18\) and \(d(v)=8\) whenever such a centre exists.

\section{Resolving the exceptions}

Suppose \(O=K_{3,3,3}\) at some \(v\in W\). Any member of \(W\) in
\(O\) would have degree eight and its link would contain the
\(K_{3,3}\) on the other two parts, contrary to Lemma~\ref{degree}.
Yet \(O\) must contain a member of \(W\).
For disjoint terminals, at least five vertices of \(O\) are internal.
Those outside \(W\) see all of \(T\) and hence form an independent
set, since two adjacent ones would form a \(K_4\) with a terminal.
There are at most three of them in \(O\). For adjacent terminals,
suppose by symmetry that \(v\) misses \(b\). The two other vertices in
the part of \(b\) miss \(b\), so neither is \(a\) and at most one is
\(c\). At least one is internal and belongs to \(W\).

Consequently, at every \(v\in W\) a valid colouring exists by
Lemma~\ref{lift}, and both terminals must be cross edges with different
outer endpoints by Lemma~\ref{cert}. Otherwise we would have a
separating colouring.

\subsection{Adjacent terminals}

Let the terminals be \(ab,ac\). For each \(v\in W\), the common
endpoint \(a\) must be in the link, since the outer endpoints differ.
Thus \(v\) sees \(a\) and misses both \(b,c\). Every other internal
vertex sees both \(b,c\). It follows, even if \(W\) is empty, that
\[
 P=N(b)\setminus\{c\}=N(c)\setminus\{b\},\qquad
 Q=V(G)\setminus(P\cup\{b,c\})\subseteq N(a).
\]
Here \(a\in P\). Both \(P\) and \(Q\) induce triangle-free graphs,
being contained in neighbourhoods.

Colour edges within either set blue and those between the sets red.
Colour every edge incident with \(b\) or \(c\) red except for \(ac\)
and, if present, \(bc\), which are blue. Any triangle in \(P\cup Q\)
meets both sets and has both colours. A triangle through just one of
\(b,c\) has a blue edge in \(P\) and at least one red edge to that
vertex. A triangle through both contains the blue edge \(bc\) and a
red edge from \(b\) to \(P\). This separates \(ab\) from \(ac\).

\subsection{Disjoint terminals}

Put \(X=V(G)\setminus(T\cup W)\). If \(V(G)=T\), take a path on
these four vertices with one terminal as its middle edge and the
endpoints of the other as its ends. Colour the path red and its
complement blue in the complete graph, then restrict to \(G\).
Both colour classes are paths before restriction. Hence an internal
vertex exists. The set \(X\) is independent because each member sees all of \(T\).
Thus \(W=\emptyset\) would
give every internal vertex degree four, contradicting Lemma~\ref{degree}.

Fix \(v\in W\) and write the terminals as \(hx,ky\) with \(h,k\in H\)
and \(x,y\in O\). Let
\[
 A=N_O(h)\cap N_O(x),\qquad B=N_O(k)\cap N_O(y).
\]
Their types collide. Every member of \(W\), used in turn as centre,
sees exactly one endpoint of each terminal.

\paragraph{Case \(X=\emptyset\).}
Each terminal lies in a triangle. Otherwise in a valid colouring we
could change that terminal alone if necessary. No such triangle uses
a vertex of \(W\), so both lie in \(T\). They are distinct since the
terminals are disjoint. Two distinct triangles on four vertices have
five edges in their union. Thus \(G[T]\) is a diamond, a \(K_4\)
with one edge missing.

Now \(A\subseteq\{y\}\) and \(B\subseteq\{x\}\), so both are empty
by Lemma~\ref{cert}. If \(xy\) were present, at least one of \(hy,kx\)
would also be present, a contradiction. Hence \(xy\) is the unique
missing edge. Applied at every centre, this shows that neither \(x\)
nor \(y\) has a neighbour outside \(T\). In a valid colouring, recolour
the two edges at \(x\) with different colours, choosing the colour
of \(hx\) opposite to that of \(ky\). Every triangle affected uses
both edges at \(x\), proving separation.

\paragraph{Case \(X\ne\emptyset\).}
As \(T\) lies in the neighbourhood of each member of \(X\), it
induces a triangle-free graph. No vertex of \(W\) sees a whole
terminal, so \(A=B=X\cap O\). Suppose this set \(C\) is nonempty.
Then \(D\) in Lemma~\ref{cert} consists precisely of \(W\cap O\).
For a vertex of \(D\), the two bits specify which endpoint of each
terminal it sees. The bits \(00\) mean that it agrees with \(v\)
on both choices.

Take the independent triple given by Lemma~\ref{cert} and make its
member missing a vertex of \(C\) the new centre. The new outer graph
still contains a member of \(X\), so the common set for the new
collision is nonempty. The other two members of the triple are in
the new outer graph by independence. They agree with the new centre
on both choices and hence have bits \(00\) in its coordinates. They
are nonadjacent, contrary to the clique condition of Lemma~\ref{cert}.

Thus \(X\cap O=\emptyset\) at every centre. Every member of \(X\)
has neighbourhood \(V(G)\setminus X\), so \(G-X\) is triangle-free.
Colour \(G-X\) blue except for one red terminal. Fix one endpoint of
this red terminal. From each vertex of \(X\) colour the edge to that
endpoint blue and all other edges red. Each triangle meets \(X\)
in exactly one vertex. At that vertex there is only one blue edge,
and a triangle on the red terminal uses that edge. Hence this
colouring is valid and separates the terminals. This proves Theorem~\ref{thm}.\hfill\qedsymbol

\section{A six-copy construction}\label{gluing}

Suppose a \(K_4\)-free positive signal sender of order \(n\) has
disjoint terminals. Start with a triangle with edges \(t_1,t_2,t_3\)
and four pairwise disjoint edges \(e_0,e_1,e_2,e_3\) off the triangle.
For each \(i=1,2,3\) attach one copy of the sender with terminals
\(e_0,e_i\) and another with terminals \(e_i,t_i\), using fresh
internal vertices each time. A valid colouring would give all three
triangle edges the colour of \(e_0\), which is impossible.

Two distinct copies meet in at most a vertex or a common terminal
edge. Each copy is induced, so a clique containing an internal vertex
lies in one copy. Among the eleven starting vertices, a clique meets at most
one of \(e_1,e_2,e_3\), and no vertex of \(e_0\) sees the triangle.
If it meets \(e_i\) for \(i>0\), its remaining vertices lie on
\(e_0\) or on \(t_i\), never on both. Thus any possible four-clique
would lie in one copy. The construction is \(K_4\)-free and has order
\[
 11+6(n-4)=6n-13\ge 6\cdot19-13=101.
\]
This lower bound applies only to the order produced by this gluing.
It does not imply \(F_e(3,3;4)\ge 101\).

\paragraph{Contributions.} Zhonghan Wang directed the investigation and checked the proof of the 19-vertex lower bound, including the colouring argument and the seven exceptional graphs. He takes responsibility for the results. OpenAI Codex assisted with proof development, implementation and testing, and drafted the manuscript. The computational evidence accompanies this preprint. It has not been peer reviewed.

\end{document}